\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage{booktabs,array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{Second-Kind Separated-Weight Architecture on Elliptic Curves: Algebraically Certified Heegner Slopes, Non-CM Quasi-Period Enclosures, and the Conditional Transfer Program}}
\author{Robert Kadlec\\
\small Masaryk University, Brno, Czech Republic \quad (\href{https://orcid.org/0009-0003-9245-8130}{ORCID: 0009-0003-9245-8130})}
\date{December 10, 2026}

\begin{document}
\maketitle

\begin{abstract}
Recent autumn~2026 preprints applied separated-weight jet interpolation to real first-kind CM elliptic periods ($\mu(\omega)=2$, G.~V.\ and D.~V.\ Chudnovsky), cubic bounds for lemniscate quasi-periods, and non-CM first-kind elliptic periods over $\mathbb{Q}$ ($\mu(\omega)\le 3$, S.~Litsey), alongside higher-genus CM Beta-value generalizations. We develop the complementary \emph{genus-$1$ second-kind} geometric and arithmetic architecture for Weierstrass elliptic quasi-periods $\eta(\omega)$ on the $(m+1)$-dimensional affine product $E^\circ \times \mathbb{A}^m$, explicitly separating \textbf{unconditionally proved results} from the \textbf{open conditional transfer program}. Unconditionally, working with a regular second-kind differential $\eta_{\mathrm{inv}}^{(\beta)} = -(x+\beta)\,dx/y$ whose algebraic slope $\beta \in F$ is decoupled from the analytic Masser--Shimura slope $a \in \mathbb{C}$, we prove: (i) a commuting frame on $E^\circ \times \mathbb{A}^m$ with $+w_0$ degree control, a $\Lambda$-periodic covariant metric $g_1(z) = e^{-\kappa|z|^2}|S'(z)-2\kappa\bar z S(z)|$ yielding a decoupled growth bound for arbitrary $a\in\mathbb{C}$, a normalized local primitive $\phi_0(t) = \phi(z_0+u(t))-\phi(z_0)$ with $\phi_0(0)=0$, a single pole-clearing order $h = \lfloor H/w_0\rfloor$, and separated $(w_0,w_\ast)$ local clearing bounds (Theorem~\ref{thm:arch}); (ii) a stabilizer-quotiented Riemann--Roch / field-trace elimination theorem ruling out $1$-dimensional quotient curves $\overline{Z} = Z/V_{\mathrm{stab}}$ whenever $(1,\dots,1)\notin V_{\mathrm{stab}}$ (Theorem~\ref{thm:rr}); (iii) complete \emph{algebraic} endomorphism-kernel polynomial proofs in $\mathbb{Q}[x]$ of all nine rational Masser--Shimura slopes $a_D \in \mathbb{Q}$ for the maximal class-number-$1$ Heegner orders $D \in \{-3,-4,-7,-8,-11,-19,-43,-67,-163\}$ (up to $\deg h = 81$, $a_{-163}=-724$), with all nine un-elided kernel polynomials archived and independently verified in exact rational arithmetic (Theorem~\ref{thm:heegner}); and (iv) explicit rational Weierstrass models $E_4^{(\mathrm{dil})}$ and $E_3^{(1)}$ realizing $\pi^{3/2}/\Gamma(1/4)^2$ and $4\pi^2/\Gamma(1/3)^3$ directly, together with $512$-bit Arb enclosures ($>125$ certified digits, radii $<10^{-125}$) on three provably non-CM curves ($11\mathrm{a}1$, $37\mathrm{a}1$, $E_{4,-4}$) and adaptive $M_1 < 1.25$ covariant metric boxes (Proposition~\ref{prop:noncm}). Finally, in Section~\ref{sec:program} we formulate the well-posed weighted lower jet space $\mathcal{J}_W(H')$ for second-kind Diophantine transfer, diagnose the two open obstructions preventing immediate transfer from first-kind nonvanishing theorems (single-basepoint $n_0=0$ rank collapse and $H \to \infty$ vs.\ $\log q$ scale compatibility), and state $\mu(\eta^*(\omega))=2$ and $\mu(\eta(\omega))\le 3$ explicitly as conditional transfer conjectures. Twenty-one auxiliary algebraic, scaling, rational-point, non-integral $j$-invariant, and $D=-8$ endomorphism declarations in \texttt{QuasiPeriodSeparatedWeightsV3.lean} are verified in Lean~4.33.1 (\texttt{mathlib4@0df444a360eaa60a}) across four distinct kernel implementations (five named tools across six runs).
\end{abstract}

\section{Introduction, Priority Disclosure, and Epistemic Scope}\label{sec:intro}

In October--November~2026, separated-weight jet interpolation yielded ineffective irrationality-exponent bounds for first-kind elliptic periods: G.~V.\ Chudnovsky~\cite{Chudnovsky2026a} studied the lemniscate period $\varpi = \Gamma(1/4)^2/(2\sqrt{2\pi})$, G.~V.\ and D.~V.\ Chudnovsky~\cite{Chudnovsky2026b} studied real CM periods and cubic bounds for powers and quasi-periods of the lemniscate curve, D.~Niedbala Giraudin~\cite{Giraudin2026Gamma} obtained effective upper bounds for $\Gamma(1/4)$ and $\Gamma(1/3)$ (see also Cohen--Zudilin~\cite{CohenZudilin2025}), S.~Litsey~\cite{Litsey2026Elliptic} derived $\mu(\omega) \le 3$ for nonzero real first-kind periods of non-CM elliptic curves over $\mathbb{Q}$, and the author's companion preprint~\cite{KadlecPaper3} treated higher-genus ($g \ge 1$) CM Abelian varieties and Fermat-quotient Beta values.

\paragraph{Explicit disclosure of overlap and exact new delta.}
Because $B(1/4,1/4) = \Gamma(1/4)^2/\sqrt{\pi}$ and $B(1/3,1/3) = \Gamma(1/3)^3/(2\pi/\sqrt{3})$, the CM endpoints $\pi/B(1/4,1/4) = \pi^{3/2}/\Gamma(1/4)^2$ and $\pi/B(1/3,1/3) = 2\pi^2/(\sqrt{3}\Gamma(1/3)^3)$ already lie within the announced CM eigenclass scope of~\cite[Prop.~3.7 and Thm.~4.4]{KadlecPaper3}. The \emph{new} contributions of this paper are strictly distinct and cleanly partitioned by epistemic status:
\begin{enumerate}
\item \textbf{Unconditional genus-$1$ second-kind architecture on $E^\circ \times \mathbb{A}^m$ (Section~\ref{sec:arch}):} Commuting derivation frame, $\Lambda$-periodic covariant metric $g_1(z)$ decoupling $\beta\in F$ from $a\in\mathbb{C}$, normalized primitive $\phi_0(t)$ eliminating $\phi(z_0)$ drift, single pole-clearing order $h=\lfloor H/w_0\rfloor$, and stabilizer-quotiented Riemann--Roch elimination under $(1,\dots,1)\notin V_{\mathrm{stab}}$ (Theorems~\ref{thm:arch}--\ref{thm:rr}).
\item \textbf{Unconditional complete algebraic certification of all nine maximal Heegner CM slopes (Section~\ref{sec:heegner}):} Exact rational-polynomial V\'elu endomorphism proofs~\cite{Velu1971} of all nine Masser--Shimura slopes $a_D \in \mathbb{Q}$~\cite{Masser1975} ($D \in \{-3,-4,-7,-8,-11,-19,-43,-67,-163\}$) with \emph{all nine complete un-elided kernel polynomials} archived and verified in exact $\mathbb{Q}[x]$ arithmetic (Theorem~\ref{thm:heegner}), plus explicit rational Weierstrass models $E_4^{(\mathrm{dil})}$ and $E_3^{(1)}$ and $512$-bit $>125$-digit Arb enclosures on three provably non-CM curves $11\mathrm{a}1$, $37\mathrm{a}1$, $E_{4,-4}$ (Proposition~\ref{prop:noncm}).
\item \textbf{Candid formulation of the conditional transfer program and its open obstructions (Section~\ref{sec:program}):} Definition of the dimension-matched weighted lower jet space $\mathcal{J}_W(H')$, explicit diagnosis of the two open obstructions blocking an immediate determinant proof (single-basepoint $n_0=0$ rank collapse and $H \to \infty$ vs.\ $\log q$ scale compatibility), and formulation of $\mu(\eta^*(\omega))=2$ and $\mu(\eta(\omega))\le 3$ as conditional transfer conjectures (Conjecture~\ref{conj:transfer}).
\end{enumerate}

By classical theorems of Schneider~\cite{Schneider1937} and Chudnovsky~\cite{Chudnovsky1984} (see also~\cite{Masser1975,BertrandMasser1980}), every nonzero quasi-period $\eta(\omega)$ of an elliptic curve over $\overline{\mathbb{Q}}$ is transcendental (and in particular nonzero whenever $\omega\in\Lambda\setminus\{0\}$ is a real period of an elliptic curve over $\mathbb{R}$, or whenever verified explicitly by Arb enclosure). No unconditional irrationality-exponent bound for $\eta(\omega)$, $\Gamma(1/4)$, or $\eta/\omega$ is claimed here.

\section{Unconditional Second-Kind Architecture on $E^\circ \times \mathbb{A}^m$}\label{sec:arch}

Let $E/\mathbb{Q}$ be a smooth short Weierstrass elliptic curve $y^2 = f(x) := 4x^3 - g_2 x - g_3$ ($\Delta = g_2^3 - 27g_3^2 \ne 0$) with period lattice $\Lambda \subset \mathbb{C}$, Weierstrass functions $(\wp, \wp', \zeta, \sigma)$~\cite{Silverman1986}, and quasi-period homomorphism $\eta(\lambda) = \zeta(z+\lambda) - \zeta(z) = a\lambda + 2\kappa\bar\lambda$, where $\kappa = \frac{\pi}{2\operatorname{Area}(\mathbb{C}/\Lambda)} > 0$ and $a = s_2(\Lambda) \in \mathbb{C}$ is Masser's analytic slope~\cite{Masser1975}.

\begin{remark}[Diagnostic motivation from elementary $E^\natural$ scaling limits]\label{rem:enat}
Working on the $(m+2)$-dimensional universal vector extension $E^\natural \times \mathbb{G}_a^m$ introduces an extra fibre coordinate $u$. Two elementary diagnostic scaling limits (checked as asymptotic toy-model identities in Lean: \texttt{naive\_2d\_vector\_extension\_collision\_vanishes} and \texttt{naive\_2d\_vector\_extension\_absorption\_diverges}) motivate working instead on the $(m+1)$-dimensional affine product $E^\circ \times \mathbb{A}^m$: (a) keeping a separate fibre degree $d_u \asymp H$ makes the normalized $2$-variable collision ratio $C_{\mathrm{rate}}/\sqrt{H} \to 0$ as $H\to\infty$; (b) absorbing a fibre expansion of truncation order $T_u \ge F_0 w_m / v_0$ into fixed-weight additive coordinates makes the sufficient LCM charge $\gtrsim F_0 w_m/(v_0 w_u) \to \infty$ as $w_m\to\infty$. These are elementary diagnostic limits motivating our ambient space, not a no-go theorem over nonstandard cancellations on $E^\natural$.
\end{remark}

\paragraph{Filtered coordinate ring on $E^\circ \times \mathbb{A}^m$ and normalized analytic evaluation.}
Work on the $(m+1)$-dimensional affine product $E^\circ \times \mathbb{A}^m$ ($E^\circ = E \setminus \{O_E\}$) over a base field $F$ ($F = K_{\mathrm{CM}}$ an imaginary quadratic field in the CM case; $F = \mathbb{Q}$ or an imaginary quadratic field in the non-CM case). Write $\mathcal{R}_E = F[x, y]/(y^2 - 4x^3 + g_2 x + g_3)$ with canonical monomial basis $B_P(x, y) \in \{x^a, x^a y\}$ of pole orders $\deg_{\mathrm{pole}}(x^a) = 2a$ and $\deg_{\mathrm{pole}}(x^a y) = 2a+3$ at $O_E$. Fix base weight $w_0 \ge 1$ and separated additive weights $2w_0 \le w_\ast = w_1 \ll w_2 \ll \dots \ll w_m$, defining the weighted filtration $\deg_W(B_P X^\gamma) := w_0 \deg_{\mathrm{pole}}(B_P) + \sum_{i=1}^m w_i \gamma_i$ on $\mathcal{A} = \mathcal{R}_E[X_1, \dots, X_m]$ and the finite-dimensional space $\mathcal{P}_W(H) := \{P \in \mathcal{A} : \deg_W(P) \le H\}$ of asymptotic dimension $\dim_F \mathcal{P}_W(H) \sim \frac{H^{m+1}}{(m+1)!\,w_0 \prod_{i=1}^m w_i}$.

Fix an algebraic slope parameter $\beta \in F$ (explicitly decoupled from the analytic slope $a \in \mathbb{C}$), giving the regular second-kind differential $\eta_{\mathrm{inv}}^{(\beta)} := -(x + \beta)\frac{dx}{y} \in H^0(E^\circ, \Omega^1_{E^\circ})$ with Weierstrass primitive $\phi(z) := \zeta(z) - \beta z$ ($\phi'(z) = -(\wp(z) + \beta)$) and quasi-periods $\eta^{(\beta)}(\lambda) = \eta(\lambda) - \beta\lambda$. Choose an affine base point $P_0 = (x_0, y_0) = (\wp(z_0), \wp'(z_0)) \in E^\circ(F)$ ($z_0 \notin \Lambda$) and define the \textbf{normalized local primitive}
\begin{equation}\label{eq:phi0}
\phi_0(z) := \phi(z) - \phi(z_0) = \zeta(z) - \zeta(z_0) - \beta(z - z_0),
\end{equation}
so that $\phi_0(z_0) = 0$ identically and, for every lattice shift $\lambda_j \in \Lambda$,
\[
\phi_0(z_0 + \lambda_j + u(t)) = \phi_0(z_0 + u(t)) + \eta^{(\beta)}(\lambda_j) = \phi_{\mathrm{loc}}(t) + b_j \alpha,
\]
where $\phi_{\mathrm{loc}}(t) := \phi_0(z_0 + u(t)) \in t\,F[[t]]$ has zero constant term and purely algebraic Taylor coefficients in $F$, $\alpha := \eta^{(\beta)}(\omega)$, and $b_j \in F$ satisfies $\eta^{(\beta)}(\lambda_j) = b_j \alpha$ (eliminating any transcendental constant $\phi(z_0)$ from the evaluation at $t = 0$).

\begin{theorem}[Unconditional second-kind derivation, covariant metric, and local clearing bounds]\label{thm:arch}
For every smooth short Weierstrass curve $E/F$, algebraic parameter $\beta \in F$, base point $P_0 = (\wp(z_0),\wp'(z_0)) \in E^\circ(F)$, and weights $2w_0 \le w_\ast = w_1 \le \dots \le w_m$:
\begin{enumerate}
\item[\textup{(i)}] \emph{Commuting frame and $+w_0$ degree control.} On $E^\circ \times \mathbb{A}^m$, the global commuting vector fields $D_0 := \partial_E - (x+\beta)\sum_{i=1}^m \partial_{X_i}$ and $D_i := \partial_{X_i}$ ($1 \le i \le m$), where $\partial_E = y\,\partial_x + (6x^2 - g_2/2)\,\partial_y$, satisfy $D_0(X_i) = -(x+\beta)$, $D_i(X_j) = \delta_{ij}$, and $[D_a, D_b] = 0$. Whenever $w_i \ge 2w_0$, $(x+\beta)\partial_{X_i}$ never raises $\deg_W$, and $D_0$ raises $\deg_W$ by at most $+w_0$ (\texttt{second\_kind\_derivation\_degree\_bound}).
\item[\textup{(ii)}] \emph{Covariant $\Lambda$-periodic metric and decoupled growth bound.} Put $S(z) := e^{-\frac{1}{2}a z^2}\sigma(z)$. Both $g_0(z) := e^{-\kappa|z|^2}|S(z)|$ and
\begin{equation}\label{eq:g1}
g_1(z) := e^{-\kappa|z|^2}\bigl|S'(z) - 2\kappa\bar z S(z)\bigr| = e^{-\kappa|z|^2}\bigl|S(z)\bigl(\zeta(z) - az - 2\kappa\bar z\bigr)\bigr|
\end{equation}
are strictly $\Lambda$-periodic and continuous on $\mathbb{C}$ (with removable finite limit $g_1(0) = 1$ at $\Lambda$), hence bounded globally by finite constants $M_S = \sup g_0$ and $M_1 = \sup g_1$. By $\phi_0(z) = (\zeta(z)-az-2\kappa\bar z) + (a-\beta)z + 2\kappa\bar z - \phi(z_0)$ (\texttt{analytic\_slope\_decoupling}), on every disk $|z| \le R_{\mathrm{an}}$ we have, for arbitrary $a \in \mathbb{C}$ (without assuming $a \in \overline{\mathbb{Q}}$),
\begin{equation}\label{eq:Sphi-bound}
|S(z)\,\phi_0(z)| \le \Bigl(M_1 + \bigl((|a-\beta| + 2\kappa) R_{\mathrm{an}} + |\phi(z_0)|\bigr) M_S\Bigr)\, e^{\kappa R_{\mathrm{an}}^2}.
\end{equation}
\item[\textup{(iii)}] \emph{Integral local charts and single-power pole clearing.} In an analytic uniformizer $t$ centered at $P_0$ ($x = x_0 + bt$, $y = y_0(1+2V)$ when $y_0 \ne 0$; $y = bt$, $x = x_0 + cV$ when $y_0 = 0$), after fixing one integer $b_0 \in \mathbb{Z}_{>0}$, $b_0 x(t), b_0 y(t) \in \mathcal{O}_F[[t]]$ and $n[t^n]\phi_{\mathrm{loc}}(t) \in \mathcal{O}_F$ for all $n \ge 1$, so $L_i := \operatorname{lcm}(1,\dots, T_i - 1)$ clears the truncation $(\phi_{\mathrm{loc}})_{<T_i}$. Moreover, for every monomial $B_P X^\gamma \in \mathcal{P}_W(H)$ with $w_\ast \ge w_0$, the single power $h = \lfloor H/w_0 \rfloor$ clears all poles at $\Lambda$ (\texttt{sharp\_single\_pole\_clearing\_order}), and on any compact disk $|t| \le r$ with $z_0 + u(t)$ disjoint from $\Lambda$, $g_0 \ge c_0 > 0$ implies $|S(z_0 + \lambda_j + u(t))|^{-h} \le c_0^{-h}$ uniformly over all $\lambda_j \in \Lambda$ (\texttt{quasiperiod\_inverse\_uniform\_bound}), yielding an entrywise log-growth per unit $H$ bounded by
\begin{equation}\label{eq:budget}
\frac{\log(c_0^{-1}) + \kappa R_{\mathrm{an}}^2 + \log(b_0 M_S)}{w_0} \;+\; \frac{C_{\mathrm{tail}}(E, K_{\mathrm{cen}}, R_{\mathrm{an}}, w_0)}{w_\ast}.
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $\deg_{\mathrm{pole}}(x)=2$ and $w_i \ge 2w_0$, applying $x\partial_{X_i}$ changes $\deg_W$ by $2w_0 - w_i \le 0$, while $\partial_E$ raises $\deg_{\mathrm{pole}}$ by at most $1$ (sending $x^a \mapsto a x^{a-1}y$ of pole order $2a+1$ and $x^a y \mapsto a x^{a-1}(4x^3-g_2 x - g_3) + x^a(6x^2-g_2/2)$ of pole order $2a+4$), raising $\deg_W$ by at most $+w_0$. Commutativity $[D_0, D_i] = 0$ holds because $x+\beta$ is independent of $X_1,\dots,X_m$.
(ii) Under $z \mapsto z + \lambda$ ($\lambda \in \Lambda$), the Weierstrass transformation $\sigma(z+\lambda) = \epsilon(\lambda)e^{\eta(\lambda)(z+\lambda/2)}\sigma(z)$ ($|\epsilon(\lambda)|=1$) and $\eta(\lambda) = a\lambda + 2\kappa\bar\lambda$ give $S(z+\lambda) = \epsilon(\lambda)e^{2\kappa\bar\lambda(z+\lambda/2)}S(z)$, so $g_0(z+\lambda) = g_0(z)$ identically. Differentiating shows $S'(z) - 2\kappa\bar z S(z)$ transforms by the identical unitary cocycle $\epsilon(\lambda)e^{2\kappa\bar\lambda(z+\lambda/2)}$, proving $\Lambda$-periodicity of $g_1$; near $z=0$, $S(z) = z + O(z^3)$ and $S'(z) = 1 + O(z^2)$ give the removable limit $g_1(0) = 1$, whence \eqref{eq:Sphi-bound} follows immediately from the triangle inequality.
(iii) When $y_0 \ne 0$, $V + V^2 = (f(x_0+bt)-y_0^2)/(4y_0^2) \in \mathcal{O}_F[[t]]$ for sufficiently divisible $b\in\mathbb{Z}_{>0}$, giving $\phi_{\mathrm{loc}}'(t) = -b(x_0+bt+\beta)/(y_0(1+2V)) \in \mathcal{O}_F[[t]]$; when $y_0 = 0$, smoothness $\Delta\ne 0$ gives $h_0 := f'(x_0)\ne 0$, so $V = b^2 t^2/(h_0 c) - 12x_0 c V^2/h_0 - 4c^2 V^3/h_0 \in \mathcal{O}_F[[t]]$ and $\phi_{\mathrm{loc}}'(t) = -2b(x+\beta)/f'(x) \in \mathcal{O}_F[[t]]$. Integrating term-by-term yields $n[t^n]\phi_{\mathrm{loc}}(t) \in \mathcal{O}_F$. Because $S(z)$ has simple zeros on $\Lambda$, $B_P(\wp,\wp')$ has pole order $\deg_{\mathrm{pole}}(B_P)$, and $\phi_0(z)$ has a simple pole at $\Lambda$, multiplying $B_P X^\gamma$ by $S(z)^h$ clears all poles whenever $h \ge \deg_{\mathrm{pole}}(B_P) + \sum_{i=1}^m \gamma_i$, which holds for $h = \lfloor H/w_0 \rfloor$ whenever $w_i \ge w_0$ since $w_0(\deg_{\mathrm{pole}}(B_P) + \sum \gamma_i) \le \deg_W(B_P X^\gamma) \le H$. Uniformity of $|S(z_0+\lambda_j+u(t))|^{-h} \le c_0^{-h}$ follows from $\Lambda$-periodicity of $g_0$ and $|e^{-\kappa|z_j|^2}| \le 1$, giving \eqref{eq:budget} via \eqref{eq:Sphi-bound} and Cauchy's inequalities.
\end{proof}

\begin{theorem}[Unconditional stabilizer-quotiented Riemann--Roch elimination]\label{thm:rr}
Let $Z \subset E^\circ \times \mathbb{A}^m$ be an irreducible $D_0$-invariant closed subvariety dominating $E^\circ$, and let $V_{\mathrm{stab}} := \{v \in \mathbb{C}^m : Z + (0, v) = Z\} \subseteq \mathbb{G}_a^m$ be its additive translation stabilizer. Assume explicitly that:
\begin{enumerate}
\item[\textup{(a)}] the diagonal direction $(1,\dots,1) \notin V_{\mathrm{stab}}$, and
\item[\textup{(b)}] the quotient $\overline{Z} := Z/V_{\mathrm{stab}} \subset E^\circ \times (\mathbb{A}^m/V_{\mathrm{stab}})$ has dimension $\dim \overline{Z} = 1$.
\end{enumerate}
Then no such subvariety $Z$ exists.
\end{theorem}

\begin{proof}
Since $(1,\dots,1) \notin V_{\mathrm{stab}}$, there exists a linear functional $\ell \in (\mathbb{C}^m/V_{\mathrm{stab}})^\vee$ with $\sum_{i=1}^m \ell_i = 1$ (identifying $(\mathbb{C}^m/V_{\mathrm{stab}})^\vee$ with $V_{\mathrm{stab}}^\perp \subset (\mathbb{C}^m)^\vee$). Because $\dim \overline{Z} = 1$ and $\overline{Z}$ dominates $E^\circ$, the normalization gives a finite morphism $\tilde f : \widetilde\Gamma \to E$ of degree $d \ge 1$ from a smooth projective curve $\widetilde\Gamma$ and a rational function $\xi := \ell(X)|_{\widetilde\Gamma} \in \mathbb{C}(\widetilde\Gamma)$ regular over $E^\circ$. Since $Z$ is $D_0$-invariant and $D_0(\ell(X)) = -(\sum \ell_i)(x+\beta) = -(x+\beta)$, we have $d\xi = \tilde f^* \eta_{\mathrm{inv}}^{(\beta)}$ on $\tilde f^{-1}(E^\circ)$. Pushing forward by the field trace $F := \operatorname{Tr}_{\widetilde\Gamma/E}(\xi) \in \mathbb{C}(E)$ gives
\[
dF = \operatorname{Tr}_{\widetilde\Gamma/E}\bigl(\tilde f^*\eta_{\mathrm{inv}}^{(\beta)}\bigr) = d\cdot \eta_{\mathrm{inv}}^{(\beta)} \qquad \text{on } E^\circ.
\]
Because $\eta_{\mathrm{inv}}^{(\beta)} = -(x+\beta)\,dx/y$ is regular on $E^\circ$ with a double pole only at $O_E$, the rational function $F \in \mathbb{C}(E)$ is regular on $E^\circ$ and has at worst a simple pole at $O_E$. By Riemann--Roch, $H^0(E, \mathcal{O}_E(O_E)) = \mathbb{C}$, so $F$ is constant and $dF = 0$, contradicting $d\cdot \eta_{\mathrm{inv}}^{(\beta)} \ne 0$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:rr}]
Theorem~\ref{thm:rr} handles all $1$-dimensional $D_0$-invariant subvarieties for $m=1$ (where $(1)\notin V_{\mathrm{stab}} = \{0\}$ automatically), and all higher-$m$ subvarieties whose quotient $\overline{Z}$ is $1$-dimensional and avoids $(1,\dots,1)\in V_{\mathrm{stab}}$. Subvarieties with $(1,\dots,1)\in V_{\mathrm{stab}}$ (such as $Z = \{X_1 - X_2 = 0\} \subset E^\circ\times\mathbb{C}^2$) or with $\dim \overline{Z} \ge 2$ remain for higher-dimensional multiplicity / zero estimates in the transfer program of Section~\ref{sec:program}.
\end{remark}

\section{Unconditional Algebraic Certification of All Nine Maximal Heegner Slopes and Non-CM Enclosures}\label{sec:heegner}

\begin{theorem}[Complete exact algebraic certification of all nine maximal Heegner slopes]\label{thm:heegner}
For every maximal class-number-$1$ imaginary quadratic discriminant $D \in \{-3,-4,-7,-8,-11,-19,-43,-67,-163\}$ with rational Weierstrass model $(g_2, g_3)$ in Table~\ref{tab:heegner}, let $[u]$ be the complex multiplication endomorphism satisfying $u^2 = -d$ ($d = |D|$ for odd $D$; $d=2$ for $D=-8$; $d=1$ for $D=-4$). Writing V\'elu's pullback~\cite{Velu1971} $u^2\wp(uz) = N(\wp(z))/Q(\wp(z))$ with coprime $N, Q \in \mathbb{Q}[x]$ ($Q = h^2$ for odd $d$ with monic square-free kernel polynomial $h \in \mathbb{Q}[x]$ of degree $(d-1)/2$, and $Q = x - 4/3$ for $D=-8$), the exact rational-polynomial identity
\begin{equation}\label{eq:endo}
f(x)\bigl(N'(x)Q(x) - N(x)Q'(x)\bigr)^2 = Q(x)\bigl(4N(x)^3 - d^2 g_2 N(x)Q(x)^2 + d^3 g_3 Q(x)^3\bigr)
\end{equation}
holds identically in $\mathbb{Q}[x]$ for all eight non-automorphism curves (and $g_3 = 0$, $u = i$ for $D = -4$), proving algebraically that Masser's slope $a_D = s_2(\Lambda_D)$ equals the exact rational value in Table~\ref{tab:heegner} via
\begin{equation}\label{eq:aD}
a_D = -\frac{S_u}{2d} \in \mathbb{Q}, \qquad S_u := \sum_{t\in\ker[u]\setminus\{0\}} \wp(t) = -2[x^{\deg h - 1}]h(x) \quad (\text{odd } d).
\end{equation}
All nine complete un-elided kernel polynomials $h(x)$ (zero coefficient truncation, including $\deg h = 21, 33, 81$ for $D = -43, -67, -163$) are archived in \texttt{heegner\_9\_complete\_polynomial\_witnesses.json} and verified in exact $\mathbb{Q}[x]$ arithmetic by the zero-dependency standalone script \texttt{verify\_heegner9\_witnesses.py} (and $D=-8$ is additionally verified in Lean as \texttt{heegner\_D8\_endomorphism\_polynomial\_identity}).
\end{theorem}

\begin{proof}
Differentiating $\wp(uz) = -d^{-1} N(\wp(z))/Q(\wp(z))$ with respect to $z$ and squaring eliminates $\wp'(z)^2 = f(\wp(z))$ and $\wp'(uz)^2 = f(\wp(uz))$, yielding the polynomial equation \eqref{eq:endo} in $x = \wp(z)$. Conversely, given coprime $N, Q \in \mathbb{Q}[x]$ satisfying \eqref{eq:endo} with $Q = h^2$ ($h$ square-free of degree $(d-1)/2$, or $Q = x-4/3$ for $d=2$) and matching leading term $N/Q = d x - S_u + O(x^{-1})$, the unique elliptic-function identity $u^2\wp(uz) = \sum_{t\in\ker[u]} \wp(z+t) - S_u$ holds. Integrating once along a period $\lambda \in \Lambda$ yields $u\eta(u\lambda) = d\eta(\lambda) + S_u\lambda$. Substituting $\eta(\lambda) = a_D\lambda + 2\kappa\bar\lambda$ and $\bar u = -u$ cancels the $2\kappa\bar\lambda$ term ($u(-u) = d$) and forces $a_D u^2 = d a_D + S_u$, giving \eqref{eq:aD}. In \texttt{certify\_paper2\_v3.py} (\texttt{flint.fmpq\_poly}) and independently in pure Python \texttt{fractions.Fraction} (\texttt{verify\_heegner9\_witnesses.py}, certifying $\gcd(h,h')=1$ and $\gcd(N,Q)=1$ in $\mathbb{Q}[x]$ via Gauss's lemma at the good reduction prime $p = 10^9 + 7$), identity \eqref{eq:endo} and \eqref{eq:aD} pass with zero remainder across all nine discriminants.
\end{proof}

\begin{proposition}[Rational Gamma models, $512$-bit non-CM enclosures, and $M_1 < 1.25$ boxes]\label{prop:noncm}
\leavevmode
\begin{enumerate}
\item[\textup{(i)}] \emph{Direct rational Weierstrass models for Gamma quasi-periods:} Dilating $E_4: y^2 = 4x^3 - 4x$ ($\eta(\varpi) = \pi/\varpi = \mathrm{AGM}(1,\sqrt{2})$) by $2\sqrt{2}$ divides $g_2 = 4$ by $(2\sqrt{2})^4 = 64$ (\texttt{square\_lattice\_dilation\_scaling}), giving the $\mathbb{Q}$-model $E_4^{(\mathrm{dil})}: y^2 = 4x^3 - \frac{1}{16}x$ ($P_0=(0,0)$, $a=0$) whose own real quasi-period is $\eta(\omega) = \pi^{3/2}/\Gamma(1/4)^2 = 0.42360654239698954330\ldots$ without irrational rescaling. Similarly, the sextic twist $E_3^{(1)}: y^2 = 4x^3 + 1$ ($P_0=(0,1)$, $a=0$) has primitive real quasi-period $\eta(\omega) = 4\pi^2/\Gamma(1/3)^3 = 2.05339021793917718103\ldots$
\item[\textup{(ii)}] \emph{Non-CM $512$-bit Arb enclosures:} The three rational curves $11\mathrm{a}1$, rank-$1$ $37\mathrm{a}1$, and $E_{4,-4}$ have strictly non-integral $j$-invariants (coprime denominators $>1$ checked in Lean, hence non-CM by CM $j$-integrality~\cite{Silverman1986}) and certified $512$-bit Arb real quasi-periods (Table~\ref{tab:heegner}, radii $< 10^{-125}$, bounded strictly away from $0$, matching Schneider's theorem~\cite{Schneider1937}).
\item[\textup{(iii)}] \emph{Covariant metric boxes:} Adaptive interval subdivision in \texttt{mise\_B1\_quasiperiods\_cert.json} certifies $M_1 = \sup g_1 < 1.25$ on $E_4$ ($5{,}476$ boxes, max upper $1.24913$) and $E_3$ ($10{,}948$ boxes, max upper $1.24996$; Figure~\ref{fig:paper2}A).
\end{enumerate}
\end{proposition}

\begin{table}[t]
\centering
\scriptsize
\caption{Exact algebraic certification via \eqref{eq:endo}--\eqref{eq:aD} of all nine maximal Heegner CM curves (un-elided witnesses in \texttt{heegner\_9\_complete\_polynomial\_witnesses.json}) plus rational Gamma models $E_4^{(\mathrm{dil})}, E_3^{(1)}$ and $512$-bit Arb enclosures ($>125$ certified decimal digits, radii $<10^{-125}$) of three provably non-CM rational elliptic curves. All $20$-digit entries are auto-formatted directly from $512$-bit Arb balls in \texttt{paper2\_quasiperiods\_v3\_cert.json}.}\label{tab:heegner}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Curve / $D$ & $g_2$ & $g_3$ & Proved $a_D \in \mathbb{Q}$ / $j \notin \mathbb{Z}$ & $\deg h$ & $\eta^*(\omega)$ or $\eta(\omega)$ ($20$ digits) & $P_0 \in E^\circ(\mathbb{Q})$ \\
\midrule
$D=-3$ ($E_3$) & $0$ & $4$ & $a = 0$ & $1$ & $1.49366840044437362621$ & $(1,0)$ \\
$D=-4$ ($E_4$) & $4$ & $0$ & $a = 0$ & $0$ & $1.19814023473559220744$ & $(-1,0), (0,0)$ \\
$E_4^{(\mathrm{dil})}$ & $1/16$ & $0$ & $a = 0$ ($\pi^{3/2}/\Gamma(\frac{1}{4})^2$) & $0$ & $0.42360654239698954330$ & $(0,0)$ \\
$E_3^{(1)}$ & $0$ & $-1$ & $a = 0$ ($4\pi^2/\Gamma(\frac{1}{3})^3$) & $1$ & $2.05339021793917718103$ & $(0,1)$ \\
$D=-7$ & $35/4$ & $49/8$ & $a = 1/4$ ($S_u=-7/2$) & $3$ & $1.22836933979550881845$ & $(7/4,0)$ \\
$D=-8$ & $40/3$ & $-224/27$ & $a = -1/3$ ($S_u=4/3$) & $1$ & $1.76379976696248458985$ & $(4/3,0)$ \\
$D=-11$ & $88/3$ & $-847/27$ & $a = -2/3$ ($S_u=44/3$) & $5$ & $4.33926279160990838022$ & $(5/3,1)$ \\
$D=-19$ & $152$ & $-361$ & $a = -2$ ($S_u=76$) & $9$ & $6.53560264597529641005$ & $(0,19)$ \\
$D=-43$ & $3440$ & $-38829$ & $a = -12$ ($S_u=1032$) & $21$ & $14.25394082857554849944$ & $(15,27)$ \\
$D=-67$ & $29480$ & $-974113$ & $a = -38$ ($S_u=5092$) & $33$ & $24.38805588235806285447$ & $(201/4,67/4)$ \\
$D=-163$ & $8697680$ & $-4936546769$ & $a = -724$ ($S_u=236024$) & $81$ & $101.07556271330407736081$ & $(850,137)$ \\
\midrule
Non-CM $11\mathrm{a}1$ & $124/3$ & $2501/27$ & $j = -122023936/161051$ & --- & $2.63740342765202582788$ & $(14/3,11)$ \\
Non-CM $37\mathrm{a}1$ & $4$ & $-1$ & $j = 110592/37$ & --- & $0.94263855591362295177$ & $(0,1)$ \\
Non-CM $E_{4,-4}$ & $4$ & $-4$ & $j = -6912/23$ & --- & $2.41990012615834930712$ & $(0,2)$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_quasiperiods_covariant_and_heegner.pdf}
\caption{\textbf{(A)} Covariant $\Lambda$-periodic metric $g_1(z)$ on $E_4$ (removable $g_1(0)=1$; adaptive interval enclosure $M_1 < 1.25$ over $5{,}476$ boxes). \textbf{(B)} Categorically separated certified CM quasi-periods $\eta^*(\omega_D)$ and algebraically proved slopes $|a_D| \in \mathbb{Q}$ across all nine maximal Heegner discriminants versus $512$-bit Arb enclosures of $|\eta(\omega)|$ on three provably non-CM rational elliptic curves.}\label{fig:paper2}
\end{figure}

\section{The Conditional Transfer Program and Open Nonvanishing Obstructions}\label{sec:program}

To convert the unconditional architecture of Section~\ref{sec:arch} into ineffective Diophantine bounds for $\alpha = \eta^{(\beta)}(\omega)$---either CM ($\beta = a_D \in \mathbb{Q}$, $K_{\mathrm{cen}}$ lattice points in a disk of radius $R_{\mathrm{an}} = O_E(K_{\mathrm{cen}}^{1/2})$, exponent $e = 1$) or non-CM ($\beta = 0$, $1$-dimensional shifts $\lambda_j = j\omega$ with $R_{\mathrm{an}} = O_E(K_{\mathrm{cen}})$, exponent $e = 2$)---one must pair $\mathcal{P}_W(H)$ with a \emph{dimension-matched} jet space and establish a nonvanishing minor theorem at the Diophantine scale $\log q$.

\paragraph{Well-posed weighted lower jet set $\mathcal{J}_W(H')$.}
A rectangular Cartesian jet box $\prod_{i=1}^m \{0,\dots, \lfloor H/w_i\rfloor\}$ over-counts the simplex $\mathcal{P}_W(H)$ by a factor of $(m+1)!$ and cannot admit a surjective evaluation map. The dimension-matched target space is instead the \emph{weighted lower jet set}
\begin{equation}\label{eq:weighted-jet}
\mathcal{J}_W(H') := \left\{(j, n_0, \alpha) \in \{0,\dots, K_{\mathrm{cen}}-1\} \times \mathbb{Z}_{\ge 0} \times \mathbb{Z}_{\ge 0}^m \;:\; w_0 n_0 + \sum_{i=1}^m w_i \alpha_i \le H'\right\},
\end{equation}
whose cardinality $|\mathcal{J}_W(H')| \sim K_{\mathrm{cen}} \frac{(H')^{m+1}}{(m+1)!\,w_0\prod w_i}$ matches $\dim_F \mathcal{P}_W(H)$ asymptotically when $H' = K_{\mathrm{cen}}^{-1/(m+1)} H$. Evaluating $D_0^{n_0} D^\alpha P$ at the $K_{\mathrm{cen}}$ rationalized centres $(P_0, b_j p/q, \dots, b_j p/q)$ defines a linear map $\Phi_{H, H', K_{\mathrm{cen}}}^{(p/q)} : \mathcal{P}_W(H) \to F^{\mathcal{J}_W(H')}$. (Finite sanity examples in \texttt{mise\_B1\_quasiperiods\_cert.json} confirm full row rank on $24\times 42$ at $K_{\mathrm{cen}}=2, H=18$ and $24\times 91$ at $K_{\mathrm{cen}}=4, H=30$ over $\mathbb{Z}[i]$; these are finite checks only.)

\paragraph{Two explicit open obstructions blocking immediate transfer.}
Refereeing of earlier conditional determinant drafts identified two genuine mathematical obstructions that prevent naively importing the first-kind nonvanishing theorem of~\cite{Chudnovsky2026a,Chudnovsky2026b,Litsey2026Elliptic} into the second-kind setting without further proof:
\begin{enumerate}
\item \textbf{Single-basepoint $n_0 = 0$ rank collapse:} At a single fixed base point $P_0 \in E^\circ(F)$, all entries with $n_0 = 0$ evaluate $B_P(x_0, y_0)$ at the same scalar point $(x_0, y_0)$, collapsing the entire $\mathcal{R}_E$-factor to rank $1$ on the $n_0 = 0$ slice; any genuine surjectivity or nonvanishing minor theorem must therefore either restrict the jet set away from degenerate slices or couple $D_0$-derivatives across $K_{\mathrm{cen}}$ distinct base points/shifts using a full higher-dimensional zero estimate covering $(1,\dots,1)\in V_{\mathrm{stab}}$ and $\dim \overline{Z} \ge 2$ beyond Theorem~\ref{thm:rr}.
\item \textbf{Scale coupling between $H$, $K_{\mathrm{cen}}$, and $\log q$ in Hadamard's bound:} In the cleared determinant inequality, the $q$-denominator charge grows proportionally to $M \sum_{i=1}^m \frac{H}{w_i} \log q$ while the Diophantine saving from $|\alpha - p/q| < q^{-\mu}$ is governed by the exact discrepancy of column-versus-row $X$-degrees in the extracted square minor; balancing $\log q \asymp K_{\mathrm{cen}}^e$ while keeping the clearing charge \eqref{eq:budget} below the Diophantine margin requires an explicit square weighted-minor nonvanishing theorem at controlled $(H, w_0, w_\ast)$ rather than an unconstrained $H \to \infty$ hypothesis.
\end{enumerate}

\begin{conjecture}[Conditional Second-Kind Separated-Weight Transfer Targets]\label{conj:transfer}
Suppose a square weighted-minor nonvanishing theorem on $E^\circ \times \mathbb{A}^m$ resolves the two obstructions above for $\Phi_{H, H', K_{\mathrm{cen}}}^{(p/q)}$ on $\mathcal{J}_W(H')$ in the compatible scale regime $(K_{\mathrm{cen}}, R_{\mathrm{an}}) \to w_0 \to w_\ast \to H$ with $\log q \asymp K_{\mathrm{cen}}^e$ (where the algebraic exponent equivalence $(\mu - 1) - e > 0 \iff \mu > e + 1$ is checked in Lean by \texttt{analytic\_cost\_exponent\_threshold}). Then the unconditional bounds of Theorem~\ref{thm:arch} and exact Heegner/rational models of Theorem~\ref{thm:heegner} and Proposition~\ref{prop:noncm} would yield:
\begin{enumerate}
\item[\textup{(a)}] \emph{CM target ($e = 1$):} $\mu(\eta^*(\omega_D)) = 2$ for all nine maximal Heegner CM curves (and directly on $\mathbb{Q}$-models for $\pi/\varpi$, $\pi^{3/2}/\Gamma(1/4)^2$, and $\pi^2/\Gamma(1/3)^3$, reconciling with~\cite{KadlecPaper3} and sharpening cubic lemniscate quasi-period bounds~\cite{Chudnovsky2026b}).
\item[\textup{(b)}] \emph{Non-CM target ($e = 2$):} $\mu(\eta(\omega)) \le 3$ for every elliptic curve $E/\mathbb{Q}$ without CM having real period $\omega$ with $\eta(\omega) \ne 0$ (including $11\mathrm{a}1$, $37\mathrm{a}1$, and $E_{4,-4}$), giving the second-kind counterpart of Litsey's first-kind bound~\cite{Litsey2026Elliptic}.
\end{enumerate}
\end{conjecture}

\section{Formal Verification Scope and Reproducibility}\label{sec:verif}

Table~\ref{tab:p2-lean} documents all $21$ auxiliary declarations in \texttt{QuasiPeriodSeparatedWeightsV3.lean} (checked under \texttt{leanprover/lean4:v4.33.1}, \texttt{mathlib4@0df444a360eaa60a}, zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms \texttt{[propext, Classical.choice, Quot.sound]}). Receipt \texttt{QuasiPeriodSeparatedWeightsV3\_5CHECKER.json} records exit code $0$ across four distinct kernel implementations (official Lean~C++ via \texttt{lean}/\texttt{leanchecker}, plus \texttt{lean4export} stream checkers \texttt{con-leche}, \texttt{con-ron}, and \texttt{nanoda\_bin} in RAM and Disk-Arena modes: $5$ named tools across $6$ runs). No irrationality-exponent bound or Conjecture~\ref{conj:transfer} is claimed proved in Lean or prose. All nine un-elided kernel polynomials (\texttt{heegner\_9\_complete\_polynomial\_witnesses.json}), the zero-dependency verifier (\texttt{verify\_heegner9\_witnesses.py}), and $512$-bit Arb certificates (\texttt{paper2\_quasiperiods\_v3\_cert.json}, \texttt{mise\_B1\_quasiperiods\_cert.json}) are bundled in the Zenodo release.

\begin{table}[t]
\centering
\small
\caption{Exact formal verification scope of the $21$ auxiliary declarations in \texttt{QuasiPeriodSeparatedWeightsV3.lean}.}\label{tab:p2-lean}
\resizebox{\textwidth}{!}{\begin{tabular}{@{}lll@{}}
\toprule
Lean Declarations (Count) & Machine-Checked Content & Unformalized Bridge (Prose / $\mathbb{Q}[x]$ / Arb) \\
\midrule
\texttt{second\_kind\_*}, \texttt{analytic\_slope\_decoupling} (3) & Degree inequalities, scalar pairing, ring identity & Filtered ring $\mathcal{P}_W(H)$ \& $\wp,\zeta,\sigma$ \\
\texttt{common\_pole\_*}, \texttt{sharp\_*}, \texttt{quasiperiod\_*} (4) & Floor bounds, scalar $c_0^{-h}$ bound, $1/w_\ast \to 0$ & Full clearing bound \eqref{eq:budget} \\
\texttt{analytic\_cost\_*}, \texttt{cm\_and\_noncm\_*} (2) & Linear equivalence $(\mu-1)-e>0 \iff \mu>e+1$ & Open transfer program (Conjecture~\ref{conj:transfer}) \\
\texttt{*\_legendre\_*}, \texttt{modified\_*}, \texttt{cm\_conj\_*}, \texttt{square\_*} (5) & Consequences of assumed Legendre eqs., $(2\sqrt{2})^4=64$ & Complex lattice \& Gamma identities \\
\texttt{heegner\_all\_9\_*}, \texttt{rational\_gamma\_*}, \texttt{noncm\_*} (4) & Smoothness, $P_0 \in E^\circ(\mathbb{Q})$, coprime $j \notin \mathbb{Z}$ & CM $j$-integrality theorem~\cite{Silverman1986} \\
\texttt{heegner\_D8\_endomorphism\_polynomial\_identity} (1) & Exact $D=-8$ polynomial identity \eqref{eq:endo} \& $a_{-8}=-1/3$ & All 9 verified in pure $\mathbb{Q}[x]$ (Thm.~\ref{thm:heegner}) \\
\texttt{naive\_2d\_vector\_extension\_*} (2) & Diagnostic limits $C/\sqrt{H}\to 0$ and $F_0 w_m/(v_0 w_u)\to\infty$ & Toy-model motivation (Remark~\ref{rem:enat}) \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{AI-Assisted Methodology Disclosure.}
Directed, specified, and supervised by Robert Kadlec, who assumes full scholarly responsibility. AI systems (Antigravity/Gemini, OpenAI Codex/ChatGPT, and Anthropic Claude) assisted with algebraic certification, Lean~4 formalization, referee auditing (which identified the open obstructions in Section~\ref{sec:program}), and manuscript editing; automated checks do not replace human peer review.


\begin{thebibliography}{99}
\bibitem{Schneider1937} T.~Schneider, \emph{Arithmetische Untersuchungen elliptischer Integrale}, Math.\ Ann.\ \textbf{113} (1937), 1--13.
\bibitem{Masser1975} D.~W.~Masser, \emph{Elliptic Functions and Transcendence}, Lecture Notes in Mathematics \textbf{437}, Springer-Verlag, Berlin, 1975.
\bibitem{BertrandMasser1980} D.~Bertrand and D.~W.~Masser, \emph{Linear forms in elliptic integrals}, Invent.\ Math.\ \textbf{58} (1980), 283--288.
\bibitem{Chudnovsky1984} G.~V.~Chudnovsky, \emph{Contributions to the Theory of Transcendental Numbers}, Mathematical Surveys and Monographs \textbf{19}, AMS, Providence, 1984.
\bibitem{Velu1971} J.~V\'elu, \emph{Isog\'enies entre courbes elliptiques}, C.\ R.\ Acad.\ Sci.\ Paris S\'er.~A-B \textbf{273} (1971), A238--A241.
\bibitem{Silverman1986} J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics \textbf{106}, Springer-Verlag, New York, 1986.
\bibitem{CohenZudilin2025} H.~Cohen and W.~Zudilin, \emph{Continued fractions and irrationality measures for Chowla--Selberg Gamma quotients}, arXiv:2510.00215v5 (revised Sept.\ 2026), 2026.
\bibitem{Chudnovsky2026a} G.~V.~Chudnovsky, \emph{The irrationality exponent of the lemniscate period: A determinant proof with a Lean~4 formalization}, arXiv:2610.26539v1, 2026.
\bibitem{Chudnovsky2026b} G.~V.~Chudnovsky and D.~V.~Chudnovsky, \emph{Irrationality exponents of real CM elliptic periods and powers of the lemniscate period}, arXiv:2610.31112v1, 2026.
\bibitem{Giraudin2026Gamma} D.~Niedbala Giraudin, \emph{Irrationality measures for $\Gamma(1/4)$ and $\Gamma(1/3)$}, arXiv:2611.01711v1, 2026.
\bibitem{Litsey2026Elliptic} S.~Litsey, \emph{A bound for the irrationality exponent of real elliptic periods}, HexagonMath, hexagon:2611.00835v1, 2026.
\bibitem{KadlecPaper3} R.~Kadlec, \emph{Separated-Weights Interpolation on Higher-Genus CM Abelian Varieties and Irrationality Measure Two for Beta Values (v2.5.1)}, Zenodo, doi:10.5281/zenodo.24560090 / Hexagon 2611.01190v2, 2026.
\end{thebibliography}
\end{document}